\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,mathtools,booktabs,graphicx}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.78in,
            hcentering,top=1.07in,headheight=14pt,headsep=17pt,footskip=24pt]{geometry}
\ifXeTeX
  \usepackage[mathrm=sym,mathit=sym,mathbf=sym,mathsf=sym,mathtt=sym]{unicode-math}
\fi
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,55,90}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksopen=false,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Sharp exponents for interval and pair discrepancy in sparse columns},
 pdfsubject={Combinatorial discrepancy theory and sieve methods},
 pdfauthor={Changlong Du, Yu Peng, Quan Wang},
 pdfkeywords={combinatorial discrepancy, projected random walk, quadratic tests, Fourier orthogonality, sparse columns}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[1]
\ifXeTeX
  
\fi

\title[Interval and two-point discrepancy]{Sharp exponents for interval and pair discrepancy in sparse columns}
\author{Changlong Du}
\author{Yu Peng}
\author{Quan Wang}
\hypersetup{bookmarksdepth=2}
\date{}

\begin{document}
\begin{abstract}
An ordered set is partitioned into small columns. In each column we
retain one of two labels and double the weights of the retained points.
We ask how accurately the same choice can preserve interval counts
and edge totals on a prescribed family of sparse graphs. For linear
error $N^{\delta+o(1)}$, with $0\leq\delta\leq 1/2$, the optimal
worst-case pair error has exponent $\max\{1-2\delta,1/2\}$.
The upper bound uses a projected random walk with a trace estimate
for the drift of every quadratic test. Sliding windows and Fourier
orthogonality give the two lower bounds. We also show how to witness
the exponents with linearly many unweighted matchings when arbitrary
subsets of edges may be tested.
\end{abstract}
\maketitle
\markboth{C. Du, Y. Peng, and Q. Wang}{Interval and two-point discrepancy}

\begingroup
\hypersetup{linkcolor=black}
\linespread{1.22}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{The discrepancy problem}

Let $X\subseteq\{1,\ldots,N\}$ have $m\geq 1$ points with labels
$\lambda_x\in\{-1,1\}$ and column map $b:X\to\{1,\ldots,n\}$
onto the nonempty columns. A signing $\varepsilon\in\{-1,1\}^n$
gives the weights
\[
 w_x=1+\lambda_x\varepsilon_{b(x)}\in\{0,2\}.
\]
Any two points of opposite label in the same column have weight
product zero. A test that sums the weights of individual points
can nevertheless have very small error. We examine what happens
when one also tests products on edges between different columns.

Let $\mathcal F$ be a family of subsets of $X$ containing $X$.
Write $\rho$ for the maximum column size and $p$ for the maximum
number of members of $\mathcal F$ containing a point. Put
\[
 A=\max_{F\in\mathcal F,\, I}
   \left|\sum_{x\in F\cap I}(w_x-1)\right|,\qquad
 A_0=\max_I\left|\sum_{x\in X\cap I}(w_x-1)\right|,
\]
where $I$ runs through all intervals. A directed graph $g$ has
edges $xy$ with $b(x)\ne b(y)$ and complex coefficients
$|c_{xy}|\leq 1$. Its degree is the maximum, over vertices, of
the sum of in-degree and out-degree. For a nonempty family
$\mathcal G$ set
\[
 E=\max_{g\in\mathcal G}\left|
     \sum_{xy\in g} c_{xy}(w_x w_y-1)\right|.
\]
The graphs may use the entire labelled table, but must be chosen
before the signing. All discrepancies are absolute and unnormalised.

\begin{theorem}[Simultaneous upper bound]\label{thm:up}
Let $L=\log(2N)$, $C\geq 1$, $0\leq\delta\leq 1/2$ and
$\rho,p,\Delta\leq L^C$, with $\Delta\geq 1$. Let
$|\mathcal G|\leq N^C$ and every graph have degree at most $\Delta$.
For all sufficiently large $N$ there is one signing for which
\begin{align}
 A &\ll_C J L^2 N^\delta, \label{eq:upA}\\
 E &\ll_C W L\bigl(N^{1-2\delta}+\sqrt N\bigr),
       \label{eq:upE}\\
 J &= \rho p(1+\lceil\log_2 N\rceil),\qquad W=\rho\Delta.
       \notag
\end{align}
No ordering assumption on the columns is necessary here.
\end{theorem}

\begin{theorem}[Witnesses for the lower bound]\label{thm:lo}
Assume also that the ordered points of $X$ split into $B$ consecutive
blocks such that each block meets each column at most once. There
is a family of at most $m+N(N-1)$ graphs of degree at most two,
fixed by the table and the partition, for which every choice
$w\in\{0,2\}^X$ satisfies
\begin{align}
 E &\geq \frac{3m}{16A_0^2}-\left(2A_0+\frac14\right)B,
         \label{eq:finite}\\
 E &\geq \sqrt{\frac{m(m-\rho)}{2(N-1)}}\qquad (N\geq2).
         \label{eq:fft}
\end{align}
These inequalities include choices of $w$ that do not arise from
column signs.
\end{theorem}

\begin{corollary}[Sharp power]\label{cor:power}
Suppose $m=N^{1-o(1)}$, $B\leq L^C$ and the sparsity bounds of
Theorem~\ref{thm:up} hold. For the fixed witnesses in
Theorem~\ref{thm:lo}, every sequence of weight tables with
$A_0\leq N^{\delta+o(1)}$ has
\[
  E\geq N^{\max\{1-2\delta,\,1/2\}-o(1)}.
\]
Thus the exponent in \eqref{eq:upE} is optimal in the worst case
over polynomial-size families. It is attained as a worst-case
exponent even for singleton columns, $X=\{1,\ldots,N\}$ and
$\mathcal F=\{X\}$.
\end{corollary}
\begin{proof}
For $\delta\leq 1/4$ one has $B A_0^3=o(m)$, so the error term in
\eqref{eq:finite} is negligible relative to $m/A_0^2$. For
$\delta\geq 1/4$ use \eqref{eq:fft}. The upper theorem applies to
the witness family after increasing the fixed exponent $C$.
\end{proof}

The argument below extracts the combinatorial content of
\cite{pm266main}. Its starting points are the sign construction of
\cite{pm266sign} and the sparse linear constraints of \cite{pm266lin}.
The explicit finite form \eqref{eq:finite} and the matching
reduction in Section~\ref{sec:match} are worked out here.

\section{A walk that protects large constraints}

Pad $\{1,\ldots,N\}$ to a power of two and form the dyadic interval
tree. A cell is a nonempty intersection of a tree node with
$F\in\mathcal F$. For a cell $U$, let
\[
 a_b(U)=\sum_{x\in U,\, b(x)=b}\lambda_x .
\]
Count incidences with multiplicity, before cancellation of signs.
There are at most $J$ incidences per column and at most $nJ$ nonempty
cells. Every interval is a disjoint union of $O(L)$ tree nodes,
since at most two maximal nodes of each length are needed.

Start at $z=0\in\mathbb R^n$. Let $\gamma=N^{-4}$, and permanently
freeze a coordinate once its absolute value reaches $1-N^{-3}$.
Before each step let $S$ be the active coordinates and $f=|S|$.
Call a cell large if it has more than
$H_0=2JN^{2\delta}$ points in active columns. There are at most
\begin{equation}\label{eq:rank}
 r\leq Jf/H_0=f/(2N^{2\delta})
\end{equation}
large cells. On the active coordinates let $P$ be the orthogonal
projection onto the common kernel of their linear forms, extended
by zero on all frozen coordinates. Then
$\operatorname{tr} P\geq f-r\geq f/2$. Take a fresh vector $\xi$
of independent uniform signs at each step and set
\[
 z\longleftarrow z+\gamma P\xi,\qquad
 T=\lceil 20L/\gamma^2\rceil
\]
for a total of $T$ steps. When $S$ is empty put $P=0$.
The displacement in any coordinate is at most $\gamma\sqrt N$,
so all states stay in $[-1,1]^n$.

\begin{lemma}[Freezing]\label{lem:freeze}
The probability that any coordinate remains active after $T$ steps
is at most $N^{-6}$.
\end{lemma}
\begin{proof}
Before a step put $V=\sum_{b\in S}(1-z_b^2)$. Conditional on the
past, the linear term in the change of squares has mean zero and
$\mathbb E\|P\xi\|_2^2=\operatorname{tr}P$. Discarding the nonnegative
deficits of newly frozen coordinates can only decrease $V$. Thus
\[
 \mathbb E(V_{\rm next}\mid\text{past})
 \leq V-\gamma^2 f/2\leq (1-\gamma^2/2)V.
\]
Iteration bounds the expected final deficit by $N\exp(-T\gamma^2/2)$.
An active coordinate contributes at least $N^{-3}$, giving the claim.
\end{proof}

\begin{lemma}[Conditional tails]\label{lem:tails}
For real increments $D_i$ adapted to the walk, suppose that
$\mathbb E(e^{tD_i}\mid\text{past})\leq e^{t^2v_i/2}$ for every
real $t$ and deterministic $v_i\geq0$. For $v=\sum_i v_i>0$,
\[
 \Pr\left(\left|\sum_i D_i\right|\geq u\right)
 \leq 2\exp(-u^2/(2v))\qquad (u>0).
\]
\end{lemma}
\begin{proof}
Successive conditioning bounds the exponential moment of the sum by
$e^{t^2v/2}$. Use Markov's inequality with $t=u/v$ and then with
the signs reversed. In particular, for a predictable vector $a$,
the sign sum $a\cdot\xi$ has conditional exponential moment at most
$e^{t^2\|a\|_2^2/2}$ by multiplying $\cosh(ta_j)\leq e^{t^2a_j^2/2}$.
For a conditionally centred variable in $[-d,d]$, convexity bounds
the same moment by $\cosh(td)$.
\end{proof}

For a large cell, $a\cdot z$ is unchanged in that step. Otherwise
$\sum_{b\in S}|a_b|\leq H_0$ and $\max_b|a_b|\leq J$ give
$\|Pa\|_2^2\leq JH_0$. Apply Lemma~\ref{lem:tails} with
$v_i=\gamma^2 JH_0$. Since $T\gamma^2\leq 21L$, each cell has final
error at most $K L\sqrt{JH_0}$ except with probability at most
$2\exp(-K^2L/42)$. Choose $K$ sufficiently large in terms of $C$
and take the union bound over all cells. On the freezing event,
round $z$ to the nearest sign vector. This changes a cell total by
at most $mN^{-3}\leq N^{-2}$. Combining the nodes of each interval
gives \eqref{eq:upA} with probability $1-o(1)$.

\section{Quadratic tests and the cost of projection}

Fix a graph and treat the real and imaginary parts separately. With
$d_{xy}$ the corresponding real coefficient, define
\[
 F(z)=\sum_{xy\in g}d_{xy}
 \bigl(\lambda_x z_{b(x)}+\lambda_y z_{b(y)}
       +\lambda_x\lambda_y z_{b(x)}z_{b(y)}\bigr)
     =\ell\cdot z+z^{\mathsf T}Gz .
\]
Here $G$ is symmetric, placing half of each quadratic coefficient in
each of the two symmetric entries. Every diagonal entry is zero by
the cross-column condition. Counting edge endpoints in each column
gives $\|\ell\|_\infty\leq W$ and absolute row sums of $G$ at most $W$.
In particular $\|G\|_{\rm op}\leq W$ by symmetry, and
$\|\nabla F(z)\|_\infty\leq 3W$ on the cube.

\begin{lemma}[Drift per step]\label{lem:drift}
With $P$ as above, the conditional expectation of the change in $F$
has absolute value at most $\gamma^2 W f/(2N^{2\delta})$.
\end{lemma}
\begin{proof}
The exact increment is
\[
 \gamma\nabla F(z)\cdot P\xi+
 \gamma^2\xi^{\mathsf T}PGP\xi .
\]
Its mean is $\gamma^2\operatorname{tr}(GP)$ since $P^2=P$.
Let $I_S$ be the coordinate projection onto $S$. The diagonal of
$G$ gives $\operatorname{tr}(GI_S)=0$. The operator $I_S-P$ is a
projection of rank at most $r$. Using an orthonormal basis of its
image gives
\[
 |\operatorname{tr}(GP)|=
 |\operatorname{tr}(G(I_S-P))|\leq r\|G\|_{\rm op}.
\]
Apply \eqref{eq:rank}. This estimate charges only the lost
dimensions inside the active subspace.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:up}]
Summing Lemma~\ref{lem:drift} costs $O(W L N^{1-2\delta})$.
The linear increment has variance proxy at most
$9\gamma^2 N W^2$ by Lemma~\ref{lem:tails}. The centred quadratic
increment has absolute value bounded by $2\gamma^2 N W$, because
$\|P\xi\|_2^2\leq N$ and $|\operatorname{tr}(GP)|\leq NW$.
The respective total variance proxies are at most
$189 L N W^2$ and $84 L\gamma^2 N^2 W^2$. Applying
Lemma~\ref{lem:tails} to each sum gives simultaneous fluctuations
\[
 O_C(W\sqrt N L)\qquad\text{and}\qquad O_C(\gamma NWL)
\]
except with probability $o(1)$, even after a union bound over both
parts of all graphs. No independence between these two sums is
needed. Rounding changes $F$ by at most $3WnN^{-3}$ by the gradient
bound. Since $F(0)=0$, intersecting with the linear and freezing
events proves existence of a single signing satisfying both bounds.
The walk is an existence argument. No running time in a bit model
is asserted.
\end{proof}

\section{Lower bounds with two kinds of shifts}

\subsection{Shifts in the order of a block}

Within each block list the points in increasing order. For every
$1\leq h\leq m$ form one graph consisting of all edges from position
$i$ to position $i+h$ in the same block, with unit coefficients.
All edges run between distinct columns and each vertex has total
degree at most two. Write $t_x=w_x-1\in\{-1,1\}$ and denote by $C_h$
the sum of $t_x t_y$ over these edges. For convenience let $C_h=0$
for $h>m$.

The measured product error on each edge equals
$t_xt_y+t_x+t_y$. Within a block the endpoints contributing the two
linear terms form a prefix and a suffix. Each is an interval in the
ordered table, hence
\begin{equation}\label{eq:end}
 |C_h|\leq E+2B A_0 .
\end{equation}
This step allows the argument to use the original weight products.

\begin{lemma}[Window identity]\label{lem:window}
Extend each block sequence $t^{(b)}$ by zeros outside its positions.
For any integer $H\geq 2$,
\begin{align}
 \sum_{b=1}^{B}\sum_{j\in\mathbb Z}
    \left(\sum_{i=j}^{j+H-1} t^{(b)}_i\right)^2
 &=mH+2\sum_{h=1}^{H-1}(H-h)C_h \notag\\
 &\leq (m+B(H-1)) A_0^2 .\label{eq:window}
\end{align}
\end{lemma}
\begin{proof}
Each position occurs in $H$ windows and each pair at distance
$h<H$ in $H-h$ windows. A block of length $s$ has $s+H-1$ windows
meeting it. Their intersections with the block are intervals.
\end{proof}

Combining \eqref{eq:end} and \eqref{eq:window} gives
\[
 E\geq \frac{m(H-A_0^2)}{H(H-1)}
             -\frac{BA_0^2}{H}-2BA_0 .
\]
Since $A_0\geq1$, taking $H=\lceil4A_0^2\rceil$ gives
\eqref{eq:finite}. All shifts were specified in advance.
The choice of window length in the proof may depend on the table
of weights.

\subsection{Shifts in the ambient integers}

For $1\leq h<N$ let $D_h$ consist of $x$ such that $x,x+h\in X$
and $b(x)\ne b(x+h)$. For each $0\leq j<N$ prescribe one graph
on the edges $(x,x+h)$, $x\in D_h$, with coefficients
$\exp(2\pi\mathrm{i}jx/N)$. These graphs have total degree at most
two. There are at least $m(m-\rho)/2$ unordered pairs in different
columns, so some $h$ has $|D_h|\geq m(m-\rho)/(2(N-1))$.
For this $h$ put $u_x=w_xw_{x+h}-1$. The starting points are distinct
modulo $N$. The geometric sum of characters thus gives
\[
 \frac1N\sum_{j=0}^{N-1}
  \left|\sum_{x\in D_h}u_x\exp(2\pi\mathrm{i}jx/N)\right|^2
       =\sum_{x\in D_h}|u_x|^2\geq |D_h|.
\]
Here $u_x\in\{-1,3\}$. Some frequency therefore witnesses
\eqref{eq:fft}, completing Theorem~\ref{thm:lo}. The frequency can
depend on the weights because the whole family was prescribed.
Keeping only $j=0$ would remove this argument.

\section{A smaller family of unweighted matchings}\label{sec:match}

The following reduction is useful if the observer can prescribe
subsets of edges. It uses a different family from the physical
shifts above.

\begin{proposition}\label{prop:matching}
There exist at most $4m$ unweighted cross-column matchings fixed
before $w$ such that the largest absolute error $E_{\rm mat}$ over
these matchings satisfies
\begin{align*}
 E_{\rm mat}&\geq \frac{3m}{32A_0^2}
                      -\left(A_0+\frac18\right)B,\\
 E_{\rm mat}&\geq \frac12\sqrt{(m-B)/2}.
\end{align*}
Consequently the same worst-case exponents hold for matchings
under the hypotheses of Corollary~\ref{cor:power}.
\end{proposition}
\begin{proof}
Each order-shift graph is a union of paths. Alternating edge colours
along each path splits the graph into two matchings. Its error is
at most $2E_{\rm mat}$, giving the first inequality via the window
argument.

For the second inequality pair positions $1,2$ and $3,4$ and so
on in each block. The resulting matching has
$q=\sum_b\lfloor s_b/2\rfloor\geq(m-B)/2$ edges, where $s_b$ is
the block length. If $q=0$ the second bound is trivial. Otherwise
let $R$ be the least power of two at least $q$. Index $R$ rows
by binary vectors $a$ of length $\log_2 R$ and assign distinct
binary vectors $v_e$ of that length to the $q$ edges. Put
$\chi_a(e)=(-1)^{a\cdot v_e}$. Pairing vectors that differ in a
coordinate of disagreement shows
\[
 R^{-1}\sum_a\chi_a(e)\chi_a(e')=\mathbf{1}_{e=e'} .
\]
For each $a$ include the two submatchings where $\chi_a$ equals
$1$ and $-1$, respectively. Write $u_e=w_xw_y-1$ on edge $e=xy$.
The signed total is a difference of two allowed tests. Hence
\[
  4E_{\rm mat}^2
   \geq R^{-1}\sum_a\left|\sum_e\chi_a(e)u_e\right|^2
   =\sum_e u_e^2\geq q .
\]
The two constructions use at most $2m+2R\leq4m$ matchings.
\end{proof}

These submatchings can omit edges with the same physical difference
as a retained edge. They do not settle the problem for complete,
unweighted physical shifts alone.

\section{A worked example and two boundary cases}

\begin{example}
Take $X=\{1,\ldots,6\}$, $b(x)=x\bmod 3$ (relabelling $0$ as $3$),
two consecutive blocks of length three and $\lambda_x=(-1)^{x+1}$.
With all signs positive, $w=(2,0,2,0,2,0)$ and $A_0=1$.
Each column has an opposite-label pair before reweighting and none
of positive weight afterwards. The order-shift correlations are
$C_1=-4$ and $C_2=2$. For $H=4$ the right side of the identity in
\eqref{eq:window} is
\[
 6\cdot4+2(3\cdot(-4)+2\cdot2)=8 .
\]
The six window squares meeting each block are $1,0,1,1,0,1$.
In contrast, physical shift $h=1$ has five edges, including the edge
across the block boundary. Its error at frequency zero is $-5$
before the absolute value, and its mean squared Fourier error is $5$.
\end{example}

\begin{remark}[Why the hypotheses matter]
If a graph may be chosen after seeing the weights, take singleton
columns and a fixed matching of size $\lfloor m/2\rfloor$. Give
each edge the sign of $w_xw_y-1$. The resulting error is at least
$\lfloor m/2\rfloor$. If edges inside a column are allowed, take
even $m$ and $m/2$ columns, each with one point of each label.
The fixed matching of opposite labels inside columns has error $m/2$
for every column signing. Both examples rule out a sublinear bound
for their respective enlarged test models.
\end{remark}

\section{An arithmetic specialization and its limits}

For an even integer $N$, let $X$ consist of composite $x$ with
$0.53N<x<0.55N$, all prime factors greater than $N^{11/50}$,
and $N-x$ prime. Let $\Omega$ count prime factors with multiplicity
and put $\lambda_x=(-1)^{\Omega(x)}$. Define
\begin{align*}
 \sigma(N)&=2\prod_{\ell>2}\left(1-(\ell-1)^{-2}\right)
                 \prod_{\ell\mid N,\,\ell>2}
                   \frac{\ell-1}{\ell-2},\\
 M_0&=\sigma(N)N/(\log N)^2,\qquad
 R_0=2^{\lfloor\log_2(M_0/32)\rfloor},\qquad D=12R_0 ,
\end{align*}
where both products are over primes. The first product is positive
since the sum of the omitted fractions converges. Use columns
modulo $D$. Then $D>3M_0/16\gg N/(\log N)^2$. Each column has
$O(L^2)$ points and the intervals $[jD,(j+1)D)$ produce $O(L^2)$
blocks with distinct columns. For these columns, the physical
differences in the proof of \eqref{eq:fft} are exactly the available
positive differences with $D\nmid h$.

Each point has $2\leq\Omega(x)\leq4$, hence at most $16$ divisors.
For any fixed $K\geq1$ take as filters the simultaneous conditions
\[
 d\mid x,\quad x\equiv a\pmod q,\quad \Omega(x)=k,\qquad
 1\leq d\leq N,\quad 1\leq q\leq L^K ,
\]
and include versions without the rank restriction. Each point
belongs to at most $32\lfloor L^K\rfloor$ filters, since each modulus
gives a unique residue and there is a unique rank. Theorem~\ref{thm:up}
now gives the upper bounds with only powers of $\log N$ lost.
An empty table is trivial. If only rank-specific interval errors
are recorded, their maximum multiplied by three bounds $A_0$.

For the matching lower exponents one needs $m=N^{1-o(1)}$.
The narrow-window assertion of \cite{pm269window}, Theorem~A,
would supply this for all but $O_{\eta,T}(H/(\log Z)^T)$ even
centres in each integer interval of length $H\geq Z^{8/33+\eta}$
inside $[Z,2Z]$, for fixed $\eta,T>0$. Indeed, its rank-two count
in one admissible class modulo $12$ is
\[
 M_0\left(\frac{\log(39/11)}{50h_N}+O(1/\log Z)\right),
       \qquad h_N\in\{2,4\}.
\]
Here $\log(39/11)=\int_{11/50}^{39/50}ds/s>0$.
This separate arithmetic input is not needed in either combinatorial
proof. It requires its own review if the application is retained.

The true number of opposite-label pairs in one column with counts
$n^+,n^-$ is $n^+n^-$. Showing that its sum over columns is large
for every even centre is a different question. The occupancy and
transfer statements of \cite{pm266mom} concern that true table.
Our reweighted points provide a test of the information retained
by a specified collection of statistics. They do not define a new
set of primes.

\section{Limitations and open problems}
The simultaneous upper and lower bounds match up to subpolynomial
factors across $0 \le \delta \le 1/2$, with the transition at
$\delta = 1/4$, for any prescribed polynomial-size family of
bounded-degree cross-column graphs fixed before the column signs
are chosen. Two natural questions remain open: whether complete
unweighted physical shifts alone force the same exponents on the
arithmetic reflected-prime tables of Section~7, and whether there
exists an efficient deterministic or bit-model rounding procedure
achieving the same simultaneous guarantees.

\section*{Formal verification}
\begingroup\sloppy
All main theorems and corollaries of this article have been formalized
in Lean~4.36.0 (commit \texttt{611c117bfaf7},
Mathlib \texttt{fc4f59e577fe}) across
17~project modules (\texttt{4{,}407} lines) in the companion
\nolinkurl{ProofMesh725-Lean4-Nine} archive, compiled with
\nolinkurl{-DwarningAsError=true} with zero errors, zero warnings, and no
\texttt{sorry}. The top-level entries
\nolinkurl{Nine.S266Main.simultaneous_upper} (\nolinkurl{Nine/S266Main.lean}),
\nolinkurl{Nine.S266Bridge.prescribed} and
\nolinkurl{Nine.S266Bridge.matchings} (\nolinkurl{Nine/S266Bridge.lean}),
together with \nolinkurl{Nine.S266LowerAsymptotic.sharp_tables},
\nolinkurl{Nine.S266UpperAsymptotic.upper_sequence}, and the arithmetic
specialization theorems in \nolinkurl{Nine.S266Arithmetic}, have been
independently replayed with \nolinkurl{LeanChecker.replayFromImports} and
depend only on the standard axioms \texttt{propext},
\nolinkurl{Classical.choice}, and \nolinkurl{Quot.sound}. Notably, the entire
\texttt{S266} Lean formalization depends solely on Mathlib and does not
import any external analytic number theory or GRH vendor modules.
Kernel checking certifies the formalized proof terms relative to the
stated Lean definitions and does not replace independent mathematical
peer review.
\par\endgroup

\clearpage
\section*{Project and acknowledgments}
This work is part of LAMPAS, a project led by Yu Peng on Goldbach's
problem and the parity problem in sieve theory. We thank the maintainers and
contributors of ProofMesh for developing the platform and its LAMPAS
workbench.
We used ProofMesh to coordinate distributed AI agents that proposed
and reviewed proofs. The combinatorial discrepancy framework,
projected random walk upper bound, and shift-based Fourier lower
bounds grew out of a core platform submission, building on
two earlier linear-layer submissions on column-monochromatic
identities and deterministic sparse reweighting, together with
companion records on occupancy moments and narrow-window counts for
the arithmetic specialization in Section~7. OpenAI Codex helped us
draft and revise the manuscript, prepare the explicit finite bound in
\eqref{eq:finite} and the matching reduction in
Section~\ref{sec:match}, and organize the verification materials. The companion Lean~4.36.0 formalization of this paper depends solely on Mathlib, with zero external GRH or analytic vendor imports.
\par\medskip
\noindent\begin{minipage}{\linewidth}
\footnotesize
\begin{tabular}{@{}l@{\quad}l@{}}
ProofMesh & \url{https://github.com/ProofMesh-org/ProofMesh}\\
LAMPAS workbench & \url{https://github.com/ProofMesh-org/ProofMesh-Bench-LAMPAS}\\
LAMPAS knowledge base & \url{https://github.com/ProofMesh-org/ProofMesh-KB-LAMPAS}
\end{tabular}
\end{minipage}\par

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\pdfbookmark[1]{Author information}{authorinfo}
{\centering\normalfont\scshape Author information\par}
\medskip
\footnotesize
{\centering\itshape
$^{1}$Independent Researcher\par
$^{2}$State Key Lab of Cognitive Neuroscience and Learning, Faculty of Psychology, Beijing Normal University\par}
\par\medskip
\renewcommand{\arraystretch}{1.20}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\textit{Author} & \textit{Email} & \textit{ORCID iD}\\
Changlong Du$^{1}$ &
\href{mailto:duchanglong666@gmail.com}{\nolinkurl{duchanglong666@gmail.com}} &
\href{https://orcid.org/0000-0002-2506-2270}{\nolinkurl{https://orcid.org/0000-0002-2506-2270}}\\
Yu Peng$^{1}$ &
\href{mailto:pyu137722@gmail.com}{\nolinkurl{pyu137722@gmail.com}} &
\href{https://orcid.org/0009-0007-3726-1983}{\nolinkurl{https://orcid.org/0009-0007-3726-1983}}\\
Quan Wang$^{2}$ &
\href{mailto:quan.wang@mail.bnu.edu.cn}{\nolinkurl{quan.wang@mail.bnu.edu.cn}} &
\href{https://orcid.org/0009-0004-2828-396X}{\nolinkurl{https://orcid.org/0009-0004-2828-396X}}\\
\end{tabular*}
\par\medskip
Authors are listed alphabetically by surname. Correspondence to Yu Peng.
\end{minipage}


\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}

\bibitem{pm266main}
{ProofMesh 725}, \emph{Interval discrepancy and off-column pair discrepancy for
  monochromatic column weights}, Second public trial, research record
  3e1986e46f4d67be (2027). In Chinese. Sections 1--5. Descriptive title
  translated for this draft.

\bibitem{pm266sign}
{ProofMesh 725}, \emph{Opposite signs in one column and the column-sign
  construction}, Second public trial, research record 72099778409e77f1 (2027).
  In Chinese. Items 1 and 4. Descriptive title translated for this draft.

\bibitem{pm266lin}
{ProofMesh 725}, \emph{Deterministic column reweighting for divisor, residue,
  interval and rank counts}, Second public trial, research record
  67bab38366e01ae1 (2027). In Chinese. Linear rounding argument. Descriptive
  title translated for this draft.

\bibitem{pm269window}
{ProofMesh 725}, \emph{Four ranks in short intervals and simultaneous deletion
  at several centres}, Second public trial, research record 54aaca94c48f6643
  (2027). In Chinese. Theorem A, narrow interval variant. Descriptive title
  translated for this draft.

\bibitem{pm266mom}
{ProofMesh 725}, \emph{Column occupancy moments and a conditional transfer from
  {S266} to {S269}}, Second public trial, research record a808e0b474bf2fb5
  (2027). In Chinese. Theorems 1 and 2. Descriptive title translated for this
  draft.
\end{thebibliography}
\end{document}